\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,microtype,enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks,pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newcommand{\gen}[1]{\langle #1\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Alt}{Alt}
\newcommand{\lean}[1]{\texttt{#1}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb R}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{207B}{\ensuremath{^{-}}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{^{1}}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B9}{\ensuremath{\iota}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\hypersetup{pdftitle={A root adjunction to a free group that is not linear of degree two}}

\begin{document}
\title[A root adjunction that is not linear of degree two]{A root adjunction to a free group\\ that is not linear of degree two}
\subjclass[2020]{Primary 20E06; Secondary 20F05, 20H20, 68V20}
\keywords{free group, adjoining roots, linear group, one-relator group, Kourovka Notebook, Lean}
\thanks{\textsuperscript{*}The proof, the Lean formalization and the text were produced by AI models: GPT-6.3 Astra (OpenAI) and Claude Opus 5.6 (Anthropic).}
\thanks{The proofs of Theorem~\ref{main} and Proposition~\ref{psl} have been checked in Lean.}
\dedicatory{\normalsize\upshape Hang Lu Su\textsuperscript{*}}
\date{December 2026}

\begin{abstract}
Let $F$ be the free group on $a$ and $b$, and let $w=a^4ba^2b^{-1}$. This word is not a proper power. We show that the group $\gen{F,t\mid t^2=w}$ has no faithful representation by $2\times2$ matrices over any field. This gives a negative answer to Problem 20.39 of the Kourovka Notebook, posed by A.~Jaikin-Zapirain in 2022. The proof is elementary, and it has been formalized in Lean~4 with only mathlib as a dependency.
\end{abstract}
\maketitle

\section{Introduction}

A.~Jaikin-Zapirain asked the following question in the Kourovka Notebook \cite[20.39]{Kou}:
\begin{quote}
Let $F$ be a non-abelian finitely generated free group, $1\neq w\in F$, and $n\geqslant1$. Is the group $\gen{F,t\mid t^n=w}$ linear of degree $2$ over a field of characteristic $0$ if $w$ is not a proper power in $F$?
\end{quote}
A group is linear of degree $2$ over a field $K$ if it is isomorphic to a subgroup of $\GL_2(K)$. An element is a proper power if it has the form $v^m$ with $m\ge2$. We show that the answer is no.

\begin{theorem}\label{main}
Let $F$ be the free group on $a$ and $b$, and let $w=a^4ba^2b^{-1}$. Then $w\ne1$, the element $w$ is not a proper power in $F$, and for every field $K$ the group
\[
G=\gen{F,t\mid t^2=w}
\]
has no faithful representation in $\GL_2(K)$.
\end{theorem}

The question is motivated by another one, whether the free $\mathbb Q$-group $F^{\mathbb Q}$ is linear over a field \cite[13.39(b)]{Kou}. That group arises from $F$ by adjoining roots repeatedly. Jaikin-Zapirain proved that all its finitely generated subgroups are linear over $\mathbb Z$ \cite[Theorem~6.1]{JZ}. That theorem gives no uniform bound on the degree. For the subgroups of $F^{\mathbb Q}$ of the form $\gen{F,t\mid t^n=u}$, G.~Baumslag proved that the Magnus homomorphism into a ring of power series is injective \cite{Bau}; we rely here on the account in \cite[13.39]{Kou}. Theorem~\ref{main} says nothing about representations of degree greater than $2$, so it does not settle whether $F^{\mathbb Q}$ is linear over a field.

\subsection*{Why there is an obstruction}
Put $x=a$ and $y=bab^{-1}$, so that $w=x^4y^2$. In every representation the images of $x$ and $y$ are conjugate, and so they have the same trace and the same determinant $\delta$. By the Cayley--Hamilton theorem a square root $s$ of a $2\times2$ matrix $u$ satisfies $\tr(s)\,s=u+\det(s)$. Let $u=x^4y^2$, so that $\det s=\pm\delta^3$. If $\tr(s)=0$, then $u$ is scalar and commutes with the image of $b$. If $\tr(s)\neq0$, then $s$ satisfies
\[
s\,yx^{-1}s=x^3y^3\quad\text{or}\quad s\,y^{-1}x^{-2}s=x^2y
\]
according to the sign. This is proved in Section~\ref{sec:matrices}. In Section~\ref{sec:proof} we show that $w$ does not commute with $b$ in $G$ and that the corresponding relations between $t$, $x$ and $y$ fail in $G$, by a homomorphism to the symmetric group of degree~$6$.

\subsection*{Relation to earlier work}
The group $G$ is an amalgamated product of the free groups $F$ and $\gen t$ over a cyclic subgroup, in other words a cyclically pinched one-relator group.

That one-relator groups can fail to have faithful representations of degree $2$ is known for two generators. Button \cite[Proposition~4.2]{But} shows, by an argument based on results of Magnus, that this is the typical behaviour of random presentations with two generators and one relator. The group $G$ is not generated by two elements, since its abelianization is $\mathbb Z^2\oplus\mathbb Z/2$. The dimension of the variety of representations in $\SL_2(\mathbb C)$ of the groups $\gen{F,t\mid t^n=w}$ has been studied by Liriano, see \cite{Lir}.

\subsection*{Formalization}
Theorem~\ref{main} and Proposition~\ref{psl} have been formalized in Lean~4 with only the library mathlib as a dependency. The formal proof follows Sections~\ref{sec:matrices} and~\ref{sec:proof} and the proof of Proposition~\ref{psl}. Section~\ref{sec:lean} gives the formal statements and says where the intermediate results are stated differently. The comparison with earlier work above and Remark~\ref{even} are not part of the formal proof.

\section{Two matrix relations}\label{sec:matrices}

Let $K$ be a field. We write scalars for scalar matrices. For a $2\times2$ matrix $M$ over $K$ the Cayley--Hamilton theorem says that
\begin{equation}\label{ch}
M^2=\tr(M)\,M-\det M .
\end{equation}

\begin{lemma}\label{basic}
Let $X$ and $Y$ be $2\times2$ matrices over $K$ with the same trace and the same determinant $\delta$. Then
\begin{enumerate}
\item $X(X-Y)Y=\delta(X-Y)$,
\item $\tr(X^4Y^2)=\tr(X^2Y^4)$,
\item $(X^4Y^2+\delta^3)\,Y=X\,(X^2Y^4+\delta^3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\tau$ be the common trace. By \eqref{ch},
\[
X^2Y-XY^2=(\tau X-\delta)Y-X(\tau Y-\delta)=\delta(X-Y),
\]
which is (i). By \eqref{ch} the matrices $X^2$ and $Y^2$ also have the same trace, and both have determinant $\delta^2$. So (i) applies to them and gives $X^4Y^2-X^2Y^4=\delta^2(X^2-Y^2)$. The right-hand side has trace $0$, and (ii) follows. If we apply (i) three times, we get $X^3(X-Y)Y^3=\delta^3(X-Y)$, that is, $X^4Y^3+\delta^3Y=X^3Y^4+\delta^3X$. This is (iii).
\end{proof}

\begin{proposition}\label{relations}
Let $x,y,s\in\GL_2(K)$ with $\tr x=\tr y$, $\det x=\det y$ and $s^2=x^4y^2$. Then one of the following holds:
\begin{enumerate}
\item $s^2$ is a scalar matrix;
\item $s\,yx^{-1}s=x^3y^3$;
\item $s\,y^{-1}x^{-2}s=x^2y$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\delta=\det x=\det y$ and $\sigma=\tr s$. If $\sigma=0$, then $s^2=-\det s$ by \eqref{ch}, and (i) holds. Let $\sigma\neq0$. From $(\det s)^2=\delta^6$ we get $\det s=\delta^3$ or $\det s=-\delta^3$, and \eqref{ch} says that
\begin{equation}\label{root}
\sigma s=x^4y^2+\det s .
\end{equation}

Suppose first that $\det s=\delta^3$. Put $n=x^{-1}sy$. By \eqref{root} and Lemma~\ref{basic}(iii),
\[
x\,(\sigma n)=\sigma sy=(x^4y^2+\delta^3)\,y=x\,(x^2y^4+\delta^3),
\]
hence $\sigma n=x^2y^4+\delta^3$. We have $\det n=\det s=\delta^3$. By Lemma~\ref{basic}(ii) the matrices $\sigma n$ and $\sigma s$ have the same trace, so $\tr n=\sigma$. Now \eqref{ch} gives
\[
n^2=\sigma n-\delta^3=x^2y^4 .
\]
Since $s=xny^{-1}$, it follows that $s\,yx^{-1}s=xn^2y^{-1}=x^3y^3$. This is (ii).

Now suppose that $\det s=-\delta^3$. Put $h=x^2y$ and $z=sh^{-1}$. Then $\det h=\delta^3$ and $\det z=-1$. Since $x^4y^2=(x^2hx^{-2})h$, equation \eqref{root} gives
\[
\sigma z=(x^4y^2-\delta^3)h^{-1}=x^2hx^{-2}-\delta^3h^{-1}.
\]
By \eqref{ch} we have $\delta^3h^{-1}=\tr(h)-h$, and this matrix has trace $\tr h$. So $\sigma\tr z=\tr h-\tr h=0$ and $\tr z=0$. By \eqref{ch}, $z^2=1$. Therefore $s\,y^{-1}x^{-2}s=sh^{-1}s=z^2h=x^2y$, which is (iii).
\end{proof}

\section{Proof of the theorem}\label{sec:proof}

We multiply permutations from right to left.

\begin{lemma}\label{power}
The element $w=a^4ba^2b^{-1}$ is not a proper power in $F$, and $w\neq1$.
\end{lemma}

\begin{proof}
Let $w=v^m$ with $m\ge2$. The homomorphism $F\to\mathbb Z$ with $a\mapsto1$ and $b\mapsto0$ maps $w$ to $6$, so $m$ divides $6$. Hence $w$ is a square or a cube.

The homomorphism $F\to\Alt(4)$ with $a\mapsto(1\,2\,3)$ and $b\mapsto(1\,2)(3\,4)$ maps $w$ to $(1\,3)(2\,4)$. This element has order $2$, and in $\Alt(4)$ no square has order~$2$. So $w$ is not a square. The homomorphism $F\to\Sym(3)$ with $a\mapsto(1\,2\,3)$ and $b\mapsto(1\,2)$ maps $w$ to $(1\,3\,2)$, which has order $3$, and in $\Sym(3)$ no cube has order~$3$. So $w$ is not a cube. Since $1=1^2$, we also get $w\ne1$.
\end{proof}

\begin{lemma}\label{fail}
In $G$ we have
\[
wb\neq bw,\qquad t\,yx^{-1}t\neq x^3y^3,\qquad t\,y^{-1}x^{-2}t\neq x^2y,
\]
where $x=a$ and $y=bab^{-1}$.
\end{lemma}

\begin{proof}
Consider the permutations
\[
t\mapsto(1\,3\,5\,6\,2),\qquad a\mapsto(2\,4\,6\,3\,5),\qquad b\mapsto(1\,3\,6\,2)
\]
of six points. One checks that the images of $t^2$ and $a^4ba^2b^{-1}$ are both equal to $(1\,5\,2\,3\,6)$, so there is a homomorphism $\psi\colon G\to\Sym(6)$ with these values on the generators. The images of the two sides are
\[
\begin{array}{c|c|c}
 & \text{left} & \text{right}\\\hline
wb,\ bw & (1\,6\,3)(2\,5) & (1\,5)(2\,6\,3)\\
t\,yx^{-1}t,\ x^3y^3 & (1\,6\,3\,5)(2\,4) & (1\,2)(3\,4\,6\,5)\\
t\,y^{-1}x^{-2}t,\ x^2y & (1\,3)(2\,6\,5\,4) & (1\,3\,2\,5)(4\,6)
\end{array}
\]
and they are different in all three cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The first two statements are Lemma~\ref{power}. Let $\rho\colon G\to\GL_2(K)$ be a homomorphism. The matrices $\rho(x)$ and $\rho(y)$ are conjugate, so they have the same trace and the same determinant, and $\rho(t)^2=\rho(x)^4\rho(y)^2$. We apply Proposition~\ref{relations}. In case (i) the matrix $\rho(w)$ is scalar, so $\rho(wb)=\rho(bw)$. In case (ii) we have $\rho(t\,yx^{-1}t)=\rho(x^3y^3)$, and in case (iii) $\rho(t\,y^{-1}x^{-2}t)=\rho(x^2y)$. By Lemma~\ref{fail}, $\rho$ is not injective.
\end{proof}

\section{Remarks}\label{sec:remarks}

Remark~\ref{even} is not part of the formal proof. Proposition~\ref{psl} is.

\begin{remark}\label{even}
The same word serves for every even $n\ge2$. Let $G_n=\gen{F,t\mid t^n=w}$. The element $w$ has infinite order, since it is mapped to $6$ in the proof of Lemma~\ref{power}. So $G_n$ is the amalgamated product of $F$ and $\gen t$ with $w=t^n$. If $k$ is odd, then $t^{kn/2}$ is not a power of $t^n$. So the homomorphism $G\to G_n$ that is the identity on $F$ and maps $t$ to $t^{n/2}$ takes reduced words to reduced words, and it is injective by the normal form theorem. Hence $G_n$ is not linear of degree $2$ over any field. We do not know what happens for odd $n\geq3$, and we do not know for which words $w$ the group is linear of degree~$2$.
\end{remark}

\begin{proposition}\label{psl}
For every field $K$ the group $G$ does not embed in $\PGL_2(K)$. In particular, it does not embed in $\PSL_2(\mathbb R)$.
\end{proposition}

\begin{proof}
Let $\rho\colon G\to\PGL_2(K)$ be a homomorphism. We choose matrices $A,B,T$ in $\GL_2(K)$ that represent the images of $a,b,t$. Then $T^2c=A^4BA^2B^{-1}$ for some $c\in K^\times$. Let $d$ be a square root of $c$ in the algebraic closure $\overline K$ of $K$, and let $T'=dT$. Then $T'^2=A^4BA^2B^{-1}$. As in the proof of Theorem~\ref{main}, the matrices $A,B,T'$ satisfy one of three relations. So the images of $A,B,T$ in $\PGL_2(\overline K)$ satisfy the same relation. Two invertible matrices over $K$ that agree up to a scalar over $\overline K$ agree up to a scalar over $K$, so $\rho(a),\rho(b),\rho(t)$ satisfy this relation as well. By Lemma~\ref{fail}, $\rho$ is not injective. The second statement follows, because $\PSL_2(\mathbb R)$ embeds in $\PGL_2(\mathbb R)$.
\end{proof}

\section{The formal statements}\label{sec:lean}

In Lean the three notions in the question are defined as follows.
\begin{quote}\small\begin{verbatim}
def IsProperPower {G : Type*} [Group G] (w : G) : Prop :=
  ∃ (v : G) (m : ℕ), 2 ≤ m ∧ w = v ^ m

abbrev AdjoinNthRoot {α : Type*} (w : FreeGroup α) (n : ℕ) :=
  let t := FreeGroup.of (none : Option α)
  let ι := FreeGroup.map (some : α → Option α)
  PresentedGroup {t ^ n * (ι w)⁻¹}

def IsLinearOfDegreeTwo (G : Type*) [Group G] (K : Type*) [Field K] : Prop :=
  ∃ ρ : G →* GL (Fin 2) K, Function.Injective ρ
\end{verbatim}\end{quote}
The generators of $\gen{F,t\mid t^n=w}$ are the generators of $F$, embedded by \lean{some}, and one further element \lean{none}, which is $t$. Theorem~\ref{main} is
\begin{quote}\small\begin{verbatim}
theorem not_linear_of_degree_two :
    let a := FreeGroup.of (0 : Fin 2)
    let b := FreeGroup.of (1 : Fin 2)
    let w := a ^ 4 * b * a ^ 2 * b⁻¹
    1 ≠ w ∧ ¬ IsProperPower w ∧
      ∀ (K : Type u) [Field K], ¬ IsLinearOfDegreeTwo (AdjoinNthRoot w 2) K
\end{verbatim}\end{quote}
Proposition~\ref{psl} is the following two theorems.
\begin{quote}\small\begin{verbatim}
theorem not_embeds_in_pgl :
    let a := FreeGroup.of (0 : Fin 2)
    let b := FreeGroup.of (1 : Fin 2)
    let w := a ^ 4 * b * a ^ 2 * b⁻¹
    ∀ (K : Type u) [Field K],
      ¬ ∃ ρ : AdjoinNthRoot w 2 →* PGL(2, K), Function.Injective ρ

theorem not_embeds_in_psl_real :
    let a := FreeGroup.of (0 : Fin 2)
    let b := FreeGroup.of (1 : Fin 2)
    let w := a ^ 4 * b * a ^ 2 * b⁻¹
    ¬ ∃ ρ : AdjoinNthRoot w 2 →* PSL(2, ℝ), Function.Injective ρ
\end{verbatim}\end{quote}
Here \lean{PGL(2, K)} and \lean{PSL(2, ℝ)} are mathlib's groups, the quotients of $\GL_2(K)$ and $\SL_2(\mathbb R)$ by their centres.

The theorem \lean{relation} is the consequence of Proposition~\ref{relations} that is needed here, with $x=a$, $y=bab^{-1}$, and $s^2b=bs^2$ in place of (i). The two cases with $\tr s\neq0$ are the theorems \lean{word\_pos} and \lean{word\_neg}. The theorem \lean{relation\_pgl} is the same consequence in $\PGL_2(K)$. In place of the arguments with the orders of elements in Lemma~\ref{power}, Lean checks directly that the two images of $w$ are not a square and not a cube, respectively. It also checks the relation and the three inequalities in Lemma~\ref{fail}, but not the cycle decompositions given there.


\begin{thebibliography}{9}
\bibitem{Bau} G. Baumslag, \emph{On the residual nilpotence of certain one-relator groups}, Comm. Pure Appl. Math. \textbf{21} (1968), 491--506.
\bibitem{But} J. O. Button, \emph{Minimal dimension faithful linear representations of common finitely presented groups}, \url{https://arxiv.org/abs/1610.03712v1}, 2016.
\bibitem{JZ} A. Jaikin-Zapirain, \emph{Free $\mathbb Q$-groups are residually torsion-free nilpotent}, \url{https://arxiv.org/abs/2212.00402v3}, 2026.
\bibitem{Kou} E. I. Khukhro and V. D. Mazurov (eds.), \emph{Unsolved problems in group theory. The Kourovka notebook}, \url{https://arxiv.org/abs/1401.0300v52}, 2026.
\bibitem{Lir} S. Liriano, \emph{Dimension formula for the representation variety $R_{\SL_2(\mathbb C)}(G)$ of a general cyclically pinched one-relator group}, \url{https://arxiv.org/abs/2612.31779v1}, 2026.
\end{thebibliography}
\end{document}